\documentclass[10pt]{amsart}
\usepackage[a4paper,textwidth=6.4in,textheight=9.75in,centering,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,microtype,indentfirst,xcolor,graphicx}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=red,urlcolor=blue,hyperfootnotes=false]{hyperref}
\hypersetup{pdftitle={Generalized quantum cluster algebras with nonreciprocal coefficients}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\DeclareMathOperator{\Frac}{Frac}

\newcommand{\Z}{\mathbb Z}

\newcommand{\T}{\mathcal T}
\newcommand{\A}{\mathcal A}
\newcommand{\U}{\mathcal U}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title[Generalized quantum cluster algebras]{%
  \texorpdfstring{%
    \resizebox{0.96\textwidth}{!}{%
      Generalized quantum cluster algebras with nonreciprocal coefficients}%
  }{Generalized quantum cluster algebras with nonreciprocal coefficients}%
}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\textcolor{blue}{tangqy24@mails.tsinghua.edu.cn}}}
\date{}
\begin{document}
\begin{abstract}
We extend the construction of generalized quantum cluster algebras
of Bai, Chen, Ding and Xu to nonreciprocal central exchange coefficients.
We show that standard structural properties, including the Laurent
phenomenon and acyclic equality, remain valid in this setting.
We also construct quantum $F$-polynomials and establish a separation
formula.
\end{abstract}
\maketitle
\vspace{-2em}
\setcounter{tocdepth}{2}
{\small\tableofcontents}
\vspace{-1.5em}
\enlargethispage{-\baselineskip}
\section{Introduction}
\label{sec:introduction}

Cluster algebras were introduced by Fomin and Zelevinsky as an
algebraic framework for total positivity and canonical bases
\cite{FominZelevinsky2002}. They established the Laurent phenomenon
and later introduced $F$-polynomials and separation formulas
\cite{FominZelevinsky2007}. Berenstein and Zelevinsky introduced quantum cluster algebras and established the quantum Laurent phenomenon and the equality
of lower and upper bounds for acyclic seeds
\cite{BerensteinZelevinsky2005}.
Tran constructed quantum $F$-polynomials and established
separation formulas \cite{Tran2011}.

Chekhov and Shapiro introduced generalized cluster algebras in the
study of Teichm\"uller spaces of surfaces with orbifold points and
established the Laurent phenomenon \cite{ChekhovShapiro2014}.
Nakanishi developed the theory of principal coefficients and separation
formulas \cite{NakanishiSeeds2015}, and quantized generalized coefficient
mutations using higher-degree quantum dilogarithms
\cite{NakanishiQuantum2015}. Nakanishi and Rupel studied ordinary
companion cluster algebras and allowed exchange polynomials to reverse
under mutation \cite{NakanishiRupel2016}.

Bai, Chen, Ding and Xu introduced a quantization of generalized
cluster algebras of geometric type with reciprocal exchange
coefficients and proved the Laurent phenomenon in rank two
\cite{BaiChenDingXu2018}. They later established the Laurent phenomenon
in arbitrary rank and showed that the upper bound coincides with
the upper cluster algebra under a coprimality condition
\cite{BaiChenDingXu2023}. Rupel proved the quantum Laurent phenomenon
in rank two without assuming reciprocity of the exchange coefficients
\cite{Rupel2019}. In this paper, we remove the reciprocity assumption
and establish the quantum Laurent phenomenon in arbitrary rank.

Fu, Peng and Ye observed that the construction of Bai, Chen, Ding
and Xu quantizes a special class of generalized cluster algebras,
while quantization in full generality remained unclear
\cite{FuPengYe2024}. They established a Fock--Goncharov decomposition
for generalized quantum mutations and constructed rational
$F$-elements. Under the assumption that $h_{i,s}(1)>0$ for all
internal exchange coefficients, they proved polynomiality and
separation \cite[Theorem~3.11 and Corollary~3.12]{FuPengYe2024},
and suggested that this assumption might be unnecessary
\cite[Example~3.17]{FuPengYe2024}. In this paper, we extend the
quantization to nonreciprocal central exchange coefficients and
establish polynomiality and separation for arbitrary compatible
pairs without the positivity assumption.

We also mention several recent results on generalized cluster algebras. Ye and Fu studied $f$-vectors and $F$-invariants for generalized
cluster algebras \cite{FuYe2025}. Huang and Wang established generalized
quantum cluster structures on reduced L\^e--Roger--Yang skein algebras
\cite{HuangWang2026}. Using scattering diagrams, Ye and Yang removed
the condition $h_{i,s}(1)>0$ in the separation formula of Fu, Peng
and Ye for seeds with compatibility diagonal $I_n$
\cite[Theorem~10.7 and Corollary~10.8]{YY2026}. Bai, Ding and Wang
established multiplication formulas and positivity for generalized
quantum cluster variables of type $A_2^{(2)}$ \cite{BDW2026}.
These works assume reciprocity of the exchange coefficients.
It would be interesting to investigate to what extent their further
results extend to the nonreciprocal setting considered in this paper.

\medskip
\noindent\textbf{Structure of the paper.}
\hyperlink{section.2}{Section~2} introduces generalized quantum cluster algebras with
nonreciprocal exchange coefficients. \hyperlink{section.3}{Section~3} establishes the
Laurent phenomenon. \hyperlink{section.4}{Section~4} studies Newton polytopes of cluster
variables. \hyperlink{section.5}{Section~5} constructs quantum $F$-polynomials and establishes
the separation formula. \hyperlink{section.6}{Section~6} proves acyclic equality.

\medskip
\noindent\textbf{The Use of AI.}
The idea of extending the construction of generalized quantum
cluster algebras by Bai, Chen, Ding and Xu originated entirely
with the author. After the author established the new framework,
AI proved the Laurent phenomenon and several other properties
and generated the manuscript. The author subsequently checked
the proofs and simplified, revised and polished the manuscript.

\medskip
\noindent\textbf{Acknowledgments.}
The author thanks Professor Fan Xu for helpful discussions and
his patient guidance.

\section{Seeds and mutation}
\label{sec:seeds}

Throughout the paper, let
\[
R=\Z[v^{\pm1},z_1,\ldots,z_s],\qquad s\geq 0,
\]
where $v,z_1,\ldots,z_s$ are central indeterminates.
Fix integers $m\geq n\geq 1$, with the first $n$ indices mutable
and the remaining $m-n$ indices frozen, and assume that all frozen
variables are invertible. We write $e_1,\ldots,e_m$ for the standard basis of $\Z^m$ (and use $e_j$ also in $\Z^n$ when the dimension is clear), $[a]_+$ for
$\max(a,0)$ (extended coordinatewise to vectors), and $\delta_{ij}$
for the Kronecker delta.

\subsection{Quantum tori}
Let $a,b\in\Z^m$.
For a skew-symmetric integral $m\times m$ matrix
$\Lambda=(\lambda_{ij})$, set
$\Lambda(a,b)=a^T\Lambda b$ . The based quantum torus $\mathcal T_R(\Lambda)$ is the free
$R$-module with basis elements of the form $X(a)$ and product
\begin{equation}\label{eq:torus}
X(a)X(b)=v^{\Lambda(a,b)}X(a+b).
\end{equation}
Bilinearity of $\Lambda$ gives associativity.
As an iterated skew Laurent extension of $R$, the quantum torus
is a Noetherian domain and hence an Ore domain
\cite[Appendix]{BerensteinZelevinsky2005}.
Write $\mathcal F=\Frac(\mathcal T_R(\Lambda))$,
where $\Frac$ denotes the ordinary fraction field or the
Ore fraction division ring as appropriate.

A toric frame in $\mathcal F$ is an $R$-linearly independent
family $M(a)$, $a\in\Z^m$, satisfying
$M(a)M(b)=v^{\Lambda(a,b)}M(a+b)$ and generating
$\mathcal F$ as a division ring over $\Frac(R)$.
Write $X_i=M(e_i)$ and
$\mathcal T_R(M)=\bigoplus_a RM(a)$.
Then
\[
M(0)=1,\qquad M(a)^{-1}=M(-a),\qquad
M(a)M(b)=v^{2\Lambda(a,b)}M(b)M(a).
\]
Repeated application of the multiplication rule gives
\begin{equation}\label{eq:normalization}
M(a)=v^{-\sum_{i<j}\lambda_{ij}a_i a_j}
X_1^{a_1}\cdots X_m^{a_m}
\end{equation}
Conversely, for invertible generators satisfying
$X_iX_j=v^{2\lambda_{ij}}X_jX_i$,
the monomials defined by \eqref{eq:normalization}
satisfy the prescribed multiplication rule.

\subsection{Exchange data}

\begin{definition}\label{def:seed}
A generalized quantum seed with central exchange coefficients is
$\Sigma=(M,\widetilde B,\Lambda,\mathbf d,\mathbf h)$, where
$\mathbf h=(\mathbf h_1,\ldots,\mathbf h_n)$ and:
\begin{enumerate}
\item $M$ is a toric frame with skew form $\Lambda$;
\item $\widetilde B=(b_{ij})\in\mathbb Z^{m\times n}$ satisfies
\begin{equation}\label{eq:compatibility}
\Lambda \widetilde B=-\begin{pmatrix}H\\0\end{pmatrix},\qquad
H=\operatorname{diag}(\eta_1,\ldots,\eta_n),\quad
\eta_k\in\Z_{>0};
\end{equation}
\item $\mathbf d=(d_1,\ldots,d_n)$ is a list of positive integers;
\item $\mathbf h_k=(h_{k,0},\ldots,h_{k,d_k})$ has entries in $R$
and $h_{k,0}=h_{k,d_k}=1$ for $1\leq k\leq n$.
\end{enumerate}
Let $B$ be the first $n$ rows of $\widetilde B$, and let
$\widetilde b^k$ be the $k$th column of $\widetilde B$. Write
$P_k(T)=\sum_{r=0}^{d_k}h_{k,r}T^r\in R[T]$.
\end{definition}

Compatibility implies that $\widetilde B$ has full column rank and
\begin{equation}\label{eq:column-pairing}
\begin{aligned}
\Lambda(\widetilde b^k,e_j)&=\eta_k\delta_{kj}
&& (1\leq k\leq n,\ 1\leq j\leq m),\\
\eta_i b_{ij}&=-\eta_j b_{ji}
&& (1\leq i,j\leq n).
\end{aligned}
\end{equation}
Indeed, $\widetilde B^T\Lambda=(H\ \ 0)$, and $\widetilde B^T\Lambda \widetilde B=HB$ is
skew-symmetric. In particular, $b_{kk}=0$.

For $1\le k\le n$ define $\mu_k\Sigma=(M',\widetilde B',\Lambda',\mathbf d,\mathbf h')$ by
\begin{equation}\label{eq:matrix-mutation}
b'_{ij}=\begin{cases}
-b_{ij},&i=k\text{ or }j=k,\\
b_{ij}+d_k\bigl([b_{ik}]_+b_{kj}+b_{ik}[-b_{kj}]_+\bigr),
&i,j\ne k,
\end{cases}
\end{equation}
\begin{equation}\label{eq:coefficient-reversal}
h'_{k,r}=h_{k,d_k-r}\ (0\leq r\leq d_k),\qquad
h'_{j,r}=h_{j,r}\ (j\ne k),
\end{equation}
and
\begin{equation}\label{eq:exchange}
\begin{split}
M'(e_j)&=M(e_j)\quad(j\ne k),\\
M'(e_k)&=\sum_{r=0}^{d_k}h_{k,r}
M\bigl(-e_k+r[\widetilde b^k]_++(d_k-r)[-\widetilde b^k]_+\bigr).
\end{split}
\end{equation}
For a sign $\varepsilon\in\{1,-1\}$ set
\begin{equation}\label{eq:mutation-matrices}
\begin{aligned}
(E_{k,\varepsilon})_{ij}&=\delta_{ij}\quad(j\ne k),&
(E_{k,\varepsilon})_{ik}&=
\begin{cases}-1,&i=k,\\d_k[-\varepsilon b_{ik}]_+,&i\ne k.
\end{cases}\\
(F_{k,\varepsilon})_{ij}&=\delta_{ij}\quad(i\ne k),&
(F_{k,\varepsilon})_{kj}&=
\begin{cases}-1,&j=k,\\d_k[\varepsilon b_{kj}]_+,&j\ne k.
\end{cases}
\end{aligned}
\end{equation}
Here $E_{k,\varepsilon}$ is $m\times m$ and
$F_{k,\varepsilon}$ is $n\times n$. Put
\begin{equation}\label{eq:skew-mutation}
\Lambda'=E_{k,\varepsilon}^T\Lambda E_{k,\varepsilon}.
\end{equation}
The ordered normalization \eqref{eq:normalization}
with $\Lambda'$ defines $M'(a)$ for all $a\in\Z^m$.

\subsection{Seed patterns and generalized quantum cluster algebras}
Set $D=\operatorname{diag}(d_1,\ldots,d_n)$.
\begin{lemma}\label{lem:matrix-mutation}
For every $\varepsilon\in\{1,-1\}$,
\[
\widetilde B'=E_{k,\varepsilon}\widetilde B F_{k,\varepsilon},
\qquad
\Lambda'\widetilde B'=-\begin{pmatrix}H\\0\end{pmatrix}.
\]
Moreover,
\[
E_{k,1}^{T}\Lambda E_{k,1}
=E_{k,-1}^{T}\Lambda E_{k,-1},
\qquad
\mu_k^2(\widetilde B,\Lambda)=(\widetilde B,\Lambda).
\]
\end{lemma}
\begin{proof}
Write
$\overline B=\widetilde B D$, then
$\overline B^T\Lambda=(HD\ \ 0)$, and by
\eqref{eq:matrix-mutation}, ordinary matrix mutation in direction $k$
sends $\overline B$ to $\overline B'=\widetilde B'D$.
The corresponding mutation matrices in
\cite[(3.1)--(3.4)]{BerensteinZelevinsky2005} are
$\overline E_{k,\varepsilon}=E_{k,\varepsilon}$ and
$\overline F_{k,\varepsilon}=D^{-1}F_{k,\varepsilon}D$.
Hence $\widetilde B'=E_{k,\varepsilon}\widetilde B F_{k,\varepsilon}$.
The remaining assertions follow from
\cite[Propositions~3.4 and~3.6]{BerensteinZelevinsky2005}.
\end{proof}

\begin{proposition}\label{prop:seed-mutation}
The mutation \eqref{eq:matrix-mutation}--\eqref{eq:skew-mutation} is a quantum
seed mutation. It satisfies $\mu_k^2\Sigma=\Sigma$.
\end{proposition}
\begin{proof}
Write $x=M(e_k)$, $x'=M'(e_k)$, and 
$s_r=d_k[-\widetilde b^k]_++r\widetilde b^k$.
By \eqref{eq:column-pairing}, for $j\ne k$,
\[
\Lambda(-e_k+s_r,e_j)=\Lambda'(e_k,e_j),
\]
A direct computation shows that the new generators quasi-commute
according to $\Lambda'$.We next prove that the Laurent monomials in the mutated variables
are linearly independent over $R$.

Let $A$ be the quantum torus over $R$ generated by
$M(e_j)^{\pm1}$ with $j\ne k$. By the exchange relation, we have
\[
x'x=\sum_{r=0}^{d_k}h_{k,r}
 v^{\Lambda(s_r,e_k)}M(s_r),
\]
Since $\widetilde b^k\ne0$ and the endpoint coefficients are one, we get
$x'=a x^{-1}$ for some $0\ne a\in A$. In the skew Laurent extension over $\Frac(A)$,
the powers of $x'$ have distinct $x$-degrees and hence are
linearly independent over $\Frac(A)$. Together with the monomial
basis of $A$, this proves the required $R$-linear independence.
Moreover, $x=(x')^{-1}a$, so \eqref{eq:normalization} defines a
toric frame generating the same division ring.
Compatibility follows from Lemma~\ref{lem:matrix-mutation}.

By \eqref{eq:column-pairing}, $\Lambda(s_0,s_r)=0$. Hence
\begin{equation}\label{eq:involution-phase}
\Lambda'(e_k,s_r)=\Lambda(-e_k+s_0,s_r)=-\Lambda(e_k,s_r).
\end{equation}
Let $x''$ be the variable obtained by mutating again in direction $k$.
By coefficient reversal and reindexing,
$x''=\sum_{r=0}^{d_k}h_{k,r}M'(-e_k+s_r)$.
Since $M'(s_r)=M(s_r)$, we obtain
\[
x'x''=\sum_{r=0}^{d_k}h_{k,r}v^{-\Lambda(e_k,s_r)}M(s_r)=x'x.
\]
Thus $x''=x$. The remaining assertions follow from
Lemma~\ref{lem:matrix-mutation} and \eqref{eq:coefficient-reversal}.
\end{proof}

A list is \emph{reciprocal} when $h_{k,r}=h_{k,d_k-r}$ for every $r$.

\begin{proposition}\label{prop:BCDX-comparison}
For reciprocal lists, the exchange matrix
$\widetilde B^{\,\mathrm{BCDX}}=\widetilde B D$
identifies the above construction with the Bai--Chen--Ding--Xu
construction over the same central coefficient ring.
\end{proposition}
\begin{proof}
The $k$th column of $\widetilde B^{\,\mathrm{BCDX}}$ is
$d_k\widetilde b^k$, so the exchange formula of BCDX agrees with
\eqref{eq:exchange}. Compatibility becomes
\[
\Lambda\widetilde B^{\,\mathrm{BCDX}}
=-\binom{HD}{0}.
\]
By \eqref{eq:matrix-mutation}, $\widetilde B'D$ is obtained from
$\widetilde BD$ by ordinary matrix mutation in direction $k$.
The matrices $E_{k,\varepsilon}$ in the two constructions coincide,
so the skew forms mutate in the same way.
Reciprocity makes reversal fix the coefficient lists.
Conversely, the BCDX divisibility condition ensures that
$\widetilde B^{\mathrm{BCDX}}D^{-1}$ is integral, with a positive
integral compatibility diagonal.
\end{proof}

For $n\geq2$, let $\mathbb T_n$ be the $n$-regular tree whose
edges at each vertex have distinct labels $1,\ldots,n$.
For $n=1$ use a single edge. Fix a root $0$ and assign the
initial seed to it. A $k$-labeled edge applies $\mu_k$.
Proposition~\ref{prop:seed-mutation} makes this a seed pattern.
Write $\Sigma_t=(M_t,\widetilde B_t,\Lambda_t,\mathbf d,\mathbf h_t)$,
$X_{i;t}=M_t(e_i)$, and
\[
P_{k;t}(T)=\sum_{r=0}^{d_k}h_{k,r;t}T^r,\qquad
\mathcal T_t=\bigoplus_{a\in\mathbb Z^m}R M_t(a).
\]
Write $\T_{\Sigma_t}=\T_t$ and call the $X_{i;t}$ for $i\le n$ cluster variables. The seed subscript is suppressed when a single seed is in use.
All intersections below are taken in $\mathcal F$.

\begin{definition}\label{def:algebras}
Let $\mathcal K$ be the quantum torus over $R$ generated by the frozen
variables and their inverses. In particular, $\mathcal K=R$ if $m=n$. The cluster algebra
$\mathcal A(\Sigma)$ is the subalgebra generated by $\mathcal K$
and all $X_{i;t}$ with $i\leq n$. At a fixed seed $\Sigma$, put
\[
\begin{aligned}
\mathcal L(\Sigma)
&=\mathcal K\langle X_1,\ldots,X_n,X'_1,\ldots,X'_n\rangle,\\
\mathcal U(\Sigma)&=\bigcap_{t\in\mathbb T_n}\mathcal T_t,\\
\mathcal U^{\mathrm{fin}}(\Sigma)
&=\mathcal T_{\Sigma}\cap\bigcap_{k=1}^n\mathcal T_{\mu_k\Sigma}.
\end{aligned}
\]
Here $X'_k$ is the one-step mutation at $\Sigma$, and brackets
denote the subalgebra generated by the displayed elements.
These are the lower bound, upper cluster algebra, and upper bound, respectively.
\end{definition}

The directed graph of $B$ has an arrow $i\to j$ when $b_{ji}>0$. The seed is \emph{acyclic} when this graph has no
directed cycle. A source $i$ satisfies $b_{li}\geq0$ for every
mutable $l\ne i$.

\section{The Laurent phenomenon}\label{sec:laurent}

\begin{lemma}\label{lem:graded}
Let $I$ be a graded right ideal of a $\Z$-graded ring. If the highest
homogeneous component of $Q$ is a unit, then $GQ\in I$ implies $G\in I$.
\end{lemma}
\begin{proof}
Otherwise let $G_l$ be the highest component outside $I$ and $Q_m$ the
highest component of $Q$. In degree $l+m$ all terms of $GQ$ except
possibly $G_lQ_m$ lie in $I$. Thus $G_lQ_m\in I$, whence $G_l\in I$.
\end{proof}

\begin{theorem}\label{thm:laurent}
Every cluster variable is Laurent in every seed. Thus $\A(\Sigma)\subseteq\U(\Sigma)$.
\end{theorem}
\begin{proof}
Following \cite{BaiChenDingXu2023}, induct on the length $r$ of a shortest
mutation path from any $\Sigma_0$ to a seed containing $Z$, the variable
in question. The exchange formula settles $r\le1$. For $r\ge2$ extend
only the first two steps as follows, indexing seed data by $t$ at $\Sigma_t$:
\[
 \Sigma_0\xrightarrow{i}\Sigma_1\xrightarrow{j}\Sigma_2\xrightarrow{i}\Sigma_3,
 \qquad i\ne j.
\]
Write $x=M_0(e_i)$ and denote the three new variables by $z,u,w$ in order.
By induction, $Z\in\T_1\cap\T_3$, since the target seed can be reached
from either $\Sigma_1$ or $\Sigma_3$ in at most $r-1$ mutations.

It suffices to find a grading of $\T_0$ with $z$ homogeneous and
$u,w\in\T_0$ having invertible highest components. Indeed, by scalar
commutation within each torus we can clear negative powers to obtain
$G=z^NZ\in\T_0$ and $Zu^aw^b\in\T_0$ for some $N,a,b\ge0$.
Then $Gu^aw^b\in z^N\T_0$. The highest component of $u^aw^b$ is a product
of units, so Lemma~\ref{lem:graded} gives $G\in z^N\T_0$ and hence $Z\in\T_0$.

Put $c=(\widetilde B_1)_{ij}$. If $c=0$, both opposite entries vanish,
so each exchange leaves the other's column, list and relevant form
unchanged. Thus $w=x$ and $u$ is the initial $j$-exchange.
For $\deg M_0(a)=\Lambda_0(a,e_j)$ the exponent steps
$\widetilde b_0^i,\widetilde b_0^j$ have degrees $0,\eta_j>0$,
respectively. Hence $z$ is homogeneous and $u$ has a unique top monomial
with coefficient one.

If $c\ne0$. Grade $M_0(a)$ by $a_i$ and write $A$ for the degree-zero
torus. Since $z$ has degree $-1$ and normalizes $A$, the algebra
$C=\bigoplus_{k\ge0}z^kA$ has a degree-zero projection with kernel $zC$.
Take $\varepsilon=\operatorname{sgn}(c)$ and $E=E_{j,\varepsilon}$ at
$\Sigma_1$. Define
\[
\theta:\T_2\longrightarrow\T_1,\qquad
M_2(a)\longmapsto M_1(Ea).
\]
Since $\Lambda_2=E^T\Lambda_1E$, this defines an isomorphism of
quantum tori.
In $u$ the possible powers of $z$ run from $0$ to $d_j|c|$ in steps of $|c|$,
with constant term $M_1(Ee_j)=\theta(u)\in A^\times$ since $E_{ij}=0$.
Thus $u\in C$ has this unit as its highest component.

It remains to show that $w\in\T_0$ and that its highest homogeneous
component is invertible.

Let $S$ be the common torus omitting directions $i,j$, and let
$\rho:C\to A$ be the degree-zero projection.
Multiplying the exchange for $w$ by $z$ on the left gives
$zw\in S\langle u\rangle\subseteq C\cap\mathcal T_2$.
The maps $\rho$ and $\theta$ agree on $S\langle u\rangle$, since
both fix $S$ and $\rho(u)=\theta(u)$.
Thus $z(w-\theta(w))\in zC$. Left cancellation in the ambient division ring gives $w-\theta(w)\in C$.

To compute $\theta(w)$, note that $\varepsilon(\widetilde B_1)_{ji}<0$,
so $F_{j,\varepsilon}e_i=e_i$ and matrix mutation gives
$E\widetilde b_2^i=\widetilde b_1^i$ since $E^2=1$.
Set $p_t=-e_i+d_i[-\widetilde b_t^i]_+$ for $t=1,2$ and
$\ell=Ep_2-p_1$. As $E$ preserves the $i$-coordinate, $\ell_i=0$,
so compatibility gives $\Lambda_1(\ell,\widetilde b_1^i)=0$. Thus
\[
 M_1(E(p_2+s\widetilde b_2^i))=
 v^{-\Lambda_1(\ell,p_1)}M_0(\ell)M_1(p_1+s\widetilde b_1^i).
\]
Mutation at $j$ preserves the $i$-list, so summing with its coefficients
and using involutivity gives $\theta(w)=v^{-\Lambda_1(\ell,p_1)}M_0(\ell)x$.
This degree-one unit is the highest component of $w$ since $C$ has
only nonpositive degrees.
\end{proof}

\section{Newton polytopes}\label{sec:newton}

For a nonzero finite Laurent sum
$Z=\sum_a r_aM_0(a)$, put
\[
 \operatorname{Supp}_X Z=\{a:r_a\ne0\},\qquad
 \operatorname{New}_X Z=\operatorname{conv}(\operatorname{Supp}_X Z).
\]
Scalars have weight zero, while frozen coordinates may have arbitrary weights.
For $w\in\mathbb R^m$, order exponents lexicographically by
$(w^Ta,a_1,\ldots,a_m)$ and write $\operatorname{in}_w Z$ for the term
of least exponent, including its coefficient.

\begin{lemma}\label{lem:initial-terms}
On the initial quantum torus over $\operatorname{Frac}(R)$,
$\operatorname{in}_w$ extends uniquely to a multiplicative map on nonzero
Ore fractions. For fractions with distinct least exponents, the sum
has the term of smaller exponent.
\end{lemma}
\begin{proof}
Translation invariance makes the product of the two least terms the
unique contribution at the least exponent. Thus on the torus the map
is multiplicative, forcing
$\operatorname{in}_w(PQ^{-1})=\operatorname{in}_w(P)\operatorname{in}_w(Q)^{-1}$.
Passing to a common right denominator preserves this expression since
$P,Q$ acquire the same right factor. This proves independence of the
presentation and reduces the sum rule to that for Laurent sums.
For products, choose $QU=SV\ne0$. Then $Q^{-1}S=UV^{-1}$, and the
same identity holds for initial terms by multiplicativity on the torus.
This gives the product rule for $(PQ^{-1})(ST^{-1})=PU(TV)^{-1}$.
\end{proof}

The \emph{endpoint pattern} is obtained by setting all internal
exchange coefficients $h_{k,r}$ ($0<r<d_k$) to zero.
It is the ordinary quantum cluster pattern with initial exchange
matrix $\widetilde B_0D$.

\begin{theorem}\label{thm:newton-comparison}
Along any finite mutation path, corresponding cluster variables in the
two patterns have the same Newton polytope. Every vertex coefficient
in the initial based monomials is one.
\end{theorem}
\begin{proof}
Fix $w$. We show that both frames at $t$ satisfy
$\operatorname{in}_w M_t(a)=M_0(J_ta)$ for all $a\in\mathbb Z^m$ with the
same unimodular $J_t$ satisfying $J_t^T\Lambda_0J_t=\Lambda_t$. Initially $J_0=I$.
At $t\xrightarrow{k}t'$, the least exponents of the nonzero exchange
summands are
\[
 J_t(-e_k+d_k[-\widetilde b_t^k]_+)+rJ_t\widetilde b_t^k.
\]
By compatibility and unimodularity, $J_t\widetilde b_t^k\ne0$. Choose $\varepsilon=\pm1$ so
that $\varepsilon J_t\widetilde b_t^k>0$ in our order. 
The least exponent occurs uniquely at $r=0$ for $\varepsilon=1$ and at
$r=d_k$ otherwise. Both endpoints have coefficient one, so
Lemma~\ref{lem:initial-terms} gives $M_0(J_tE_{k,\varepsilon}e_k)$ as the
new initial term in both patterns. The other generators are unchanged.
Set $J_{t'}=J_tE_{k,\varepsilon}$. Then $J_{t'}$ is unimodular and
$J_{t'}^T\Lambda_0J_{t'}=\Lambda_{t'}$. By multiplicativity and
\eqref{eq:normalization}, the quantum normalization factors agree, so
$\operatorname{in}_w M_{t'}(a)=M_0(J_{t'}a)$ for every $a\in\Z^m$.

By Theorem~\ref{thm:laurent} both supports are finite. Their minima
agree for every linear functional, so their convex hulls coincide.
Choosing $w$ with a given vertex as unique minimizer shows that its
coefficient is one.
\end{proof}

\section{Quantum \texorpdfstring{$F$}{F}-polynomials}\label{sec:F}

Fix a path from $0$. For principal coefficients take
\[
 \widetilde B_0=\binom{B_0}{I_n},\qquad
 \Lambda_0=\begin{pmatrix}0&-H\\ H&-HB_0\end{pmatrix}.
\]
For $\tau=\pm1$ let $C_t^\tau$ be the bottom block along this path
starting from $\binom{\tau B_0}{I_n}$ with degrees $D$. The top block
is $\tau B_t$. Scaling the top rows by $D$ turns
\eqref{eq:matrix-mutation} into ordinary mutation with initial principal
matrix $\tau DB_0$, which is skew-symmetrized by a positive integral multiple of $HD^{-1}$. Thus the $k$th column
$c_{k;t}^\tau$ of $C_t^\tau$ is sign-coherent
\cite[Theorem~3.20]{NakanishiSeeds2015} (degrees one).
At $t\xrightarrow{k}t'$ choose $\varepsilon^\tau=\pm1$ with
$\tau\varepsilon^\tau c_{k;t}^\tau\ge0$. Since
$F_{k,\tau\varepsilon^\tau}(\tau B_t)=F_{k,\varepsilon^\tau}(B_t)$,
the bottom rows give $C_{t'}^\tau=C_t^\tau F_{k,\varepsilon^\tau}(B_t)$.
Hence $C_t^\tau$ is unimodular and the sign is unique.

In any compatible realization with the same $B_0,H,D$ and initial lists,
set $L_0^\tau=I_m$ and $L_{t'}^\tau=L_t^\tau E_{k,\varepsilon^\tau}$. Matrix mutation and $E_{k,\varepsilon^\tau}^2=I_m$ give
\begin{equation}\label{eq:transport}
 L_t^\tau\widetilde B_t=\widetilde B_0 C_t^\tau,\qquad
 (L_t^\tau)^T\Lambda_0 L_t^\tau=\Lambda_t.
\end{equation}
For $\tau=1$ write $C_t,c_{k;t},L_t,\varepsilon$ without superscripts. By the formula for $E_{k,\varepsilon}$,
the top rows of $L_t$ are $(G_t\ 0)$ independently of frozen data,
and $L_t=\operatorname{diag}(G_t,I_n)$ for principal coefficients since
$[-\varepsilon c_{k;t}]_+=0$.

The quantum torus over $R$ with basis $Y^p$ ($p\in\Z^n$) and product
$Y^pY^q=v^{p^THB_0q}Y^{p+q}$ embeds via $Y^p\mapsto\widehat Y^p=M_0(\widetilde B_0p)$
by full column rank and $\widetilde B_0^T\Lambda_0\widetilde B_0=HB_0$.
We denote the image of a fraction $P$ under the induced embedding
of division rings by $P(\widehat Y)$. Polynomials are finite sums
supported in $\Z_{\geq 0}^n$.

\begin{theorem}\label{thm:F-polynomials}
For each $1\le i\le n$ a unique polynomial $F_{i;t}$ satisfies
\begin{equation}\label{eq:generalsep}
 X_{i;t}=M_0(L_te_i)F_{i;t}(\widehat Y)
\end{equation}
in every such realization. Its support has coordinatewise least and
greatest elements $0$ and $f_{i;t}$. Its Newton polytope agrees with
that of the corresponding $F$-polynomial of the endpoint pattern
in the same generalized $Y$-coordinates. The coefficient at each
vertex $p$ is $v^{(G_te_i)^THp}$.
\end{theorem}
\begin{proof}
For $a\in\Z_{\ge0}^m$ we construct fractions $R_t(a)$ with
$M_t(a)=M_0(L_ta)R_t(a)(\widehat Y)$, starting with $R_0(a)=1$.
For $b\in\Z^m$ write $b_{\rm mut}$ for its first $n$ coordinates.
Moving $\widehat Y^p$ past $M_0(L_tb)$ to the right induces the scaling
$\sigma_{t,b}(Y^p)=v^{2p^THG_tb_{\rm mut}}Y^p$ by compatibility.
The based multiplication factors cancel by \eqref{eq:transport}, giving
\begin{equation}\label{eq:Fproduct}
 R_t(a+b)=\sigma_{t,b}(R_t(a))R_t(b)\qquad(a,b\ge0).
\end{equation}
Thus generator factors suffice, and frozen coordinates contribute
nothing since frozen factors are one and frozen scalings are trivial.

At a step in direction $k$ put $u=E_{k,\varepsilon}e_k$,
$\delta=\varepsilon c_{k;t}$ and
\[
 a_r=e_k+u+r\varepsilon\widetilde b_t^k
 =(d_k-r)[-\varepsilon\widetilde b_t^k]_++r[\varepsilon\widetilde b_t^k]_+
 \quad(0\le r\le d_k).
\]
Let $h_r$ be the current $h_{k,r}$ if $\varepsilon=1$ and
$h_{k,d_k-r}$ otherwise. Left multiplication by
$M_t(e_k)$ turns the exchange into
$\sum_r h_r v^{\Lambda_t(e_k,u)-r\varepsilon\eta_k}M_t(a_r)$.
Since $L_ta_r=L_t(e_k+u)+r\widetilde B_0\delta$ and
$\Lambda_t(e_k+u,\widetilde b_t^k)=0$, cancelling
$v^{\Lambda_t(e_k,u)}M_0(L_t(e_k+u))$ gives
\begin{equation}\label{eq:Frec}
 \sigma_{t,u}(R_t(e_k))R_{t'}(e_k)
 =\sum_{r=0}^{d_k}h_r v^{-r\varepsilon\eta_k}Y^{r\delta}R_t(a_r).
\end{equation}
Since $X_{k;t}\ne0$, we have $R_t(e_k)\ne0$. The scaling
$\sigma_{t,u}$ is an automorphism of the fraction division ring
of the $Y$-torus, so the left multiplier in \eqref{eq:Frec} is nonzero.
Define $R_{t'}(e_k)$ by left division in \eqref{eq:Frec}.
Substituting back and cancelling $M_t(e_k)$ on the left gives
the required factorization. Both recursions use only common data
and mutable coordinates, proving independence of the realization.

Write $F_{i;t}=R_t(e_i)=PQ^{-1}$ in the $Y$-torus fraction ring.
By Theorem~\ref{thm:laurent}, $M_0(-L_te_i)X_{i;t}$ is Laurent.
Right multiplication by $Q(\widehat Y)$ preserves each coset modulo
$\widetilde B_0\Z^n$ and kills no nonzero component. The product
$P(\widehat Y)$ lies in the zero coset, so the Laurent sum does too.
Thus $F_{i;t}$ is Laurent over $R$ and unique by injectivity.

For principal coefficients take $w=(0,\tau \xi)$ with $\xi>0$ coordinatewise.
By \eqref{eq:transport}, $w^TL_t^\tau\widetilde b_t^k=\tau \xi^Tc_{k;t}^\tau$
has sign $\varepsilon^\tau$ at every step. The initial-term induction of
Theorem~\ref{thm:newton-comparison} therefore selects $L_t^\tau e_i$
for every such $\xi$. Since $L_te_i$ has zero bottom block and $\widetilde B_0p$ has
bottom block $p$, the bottom block $p_\tau$ of $L_t^\tau e_i$
belongs to the support of $F_{i;t}$ and minimizes $\tau\xi^Tp$ there.
Letting $\xi$ approach each coordinate vector gives
$0=p_+\le p\le p_-=:f_{i;t}$ for every support exponent $p$.

Finally,
$M_0(L_te_i)\widehat Y^p=v^{-(G_te_i)^THp}M_0(L_te_i+\widetilde B_0p)$.
The same affine injection applies to the endpoint pattern, so
Theorem~\ref{thm:newton-comparison} gives the polytope and vertex claims.
\end{proof}

\section{Acyclic equality}\label{sec:acyclic}

At a seed $\Sigma$
fix $1\le i\le n$, write $x=X_i$, $y=X'_i$, and let $A_i$ be the torus
on the remaining variables. Put $t_i=d_i[-\widetilde b^i]_+$ and
$T_i=M(\widetilde b^i)$, central in $A_i$ by compatibility. The exchange gives
$yx=v^{\Lambda(t_i,e_i)}M(t_i)P_i(v^{\eta_i}T_i)$. For $q>0$,
\begin{equation}\label{eq:centralQ}
 y^qx^q=u_{i,q}Q_{i,q},\quad
 u_{i,q}=v^{q^2\Lambda(t_i,e_i)}M(qt_i),\quad
 Q_{i,q}=\prod_{r=1}^q P_i(v^{(2r-1)\eta_i}T_i).
\end{equation}
Indeed, $y^qx^q=\prod_{r=0}^{q-1}x^{-r}(yx)x^r$ in order of increasing $r$ from left to right,
and $x^{-r}M(a)x^r=v^{2r\Lambda(a,e_i)}M(a)$.
Consequently,
\[
x^{-r}(yx)x^r
=v^{(2r+1)\Lambda(t_i,e_i)}M(t_i)
P_i(v^{(2r+1)\eta_i}T_i).
\]
Since $T_i$ is central in $A_i$ and
$\sum_{r=0}^{q-1}(2r+1)=q^2$, the formula follows.

\begin{lemma}\label{lem:rank-one-intersection}
A finite sum $\sum_{a\in\Z}c_ax^a$ over $A_i$ with coefficients on the left
lies in the adjacent torus if and only if $c_{-q}\in A_iQ_{i,q}$ for all $q>0$.
Equivalently, the intersection consists of finite sums
\[
 c_0+\sum_{q>0}(c_qx^q+b_qy^q),\qquad c_0,c_q,b_q\in A_i.
\]
\end{lemma}
\begin{proof}
Since $x$ normalizes $A_i$ and $yx\in A_i\setminus\{0\}$, each $y^a$
is a left $\Frac(A_i)^\times$-multiple of $x^{-a}$. Comparing degree
$-q$ in the two expansions gives $c_{-q}=b_qu_{i,q}Q_{i,q}$ by
\eqref{eq:centralQ}. Conversely, $u_{i,q}$ is a unit in $A_i$, so the
divisibilities give the displayed sum. It lies in both tori since
$y=(yx)x^{-1}$ and $x=(xy)y^{-1}$ with $xy\in A_i$.
\end{proof}

\begin{theorem}\label{thm:acyclic}
For an acyclic seed, $\mathcal L=\mathcal A=\mathcal U=\mathcal U^{\rm fin}$.
\end{theorem}
\begin{proof}
By Laurentness $\mathcal L\subseteq\mathcal A\subseteq\mathcal U\subseteq\mathcal U^{\rm fin}$.
For $f\in\mathcal U^{\rm fin}$ we prove $f\in\mathcal L$ by induction on $n$.

If $B=0$ (including rank one), write
$f=\sum_a k_a X_1^{a_1}\cdots X_n^{a_n}$ with $k_a\in\mathcal K$.
For $a_i<0$, Lemma~\ref{lem:rank-one-intersection} gives
$k_a\in\mathcal K Q_{i,-a_i}$: moving $X_i^{a_i}$ to the right costs only
a power of $v$, and $Q_{i,-a_i}\in\mathcal K$ commutes with the ordered
monomials in the other mutable variables forming a left $\mathcal K$-basis of $A_i$.

For each such $i$, grade $\mathcal K$ by
$\deg M(b)=-\sum_{1\le h\le n,\,h\ne i}\Lambda(b,e_h)$.
By compatibility $T_i$ has degree zero and each other $T_h$ has degree
$-\eta_h$. Thus $Q_{i,-a_i}$ is central and homogeneous of degree zero in
$\mathcal K$, so $\mathcal KQ_{i,-a_i}$ is a graded right ideal.
The product of the previously extracted factors has highest term one. Lemma~\ref{lem:graded}
cancels that product on the right, giving
$k_a\in\mathcal K\prod_{a_i<0}Q_{i,-a_i}$ by induction.
Replacing each negative power by $(X'_i)^{-a_i}$ in the ordered monomial
introduces precisely this product on the left up to a frozen unit by
\eqref{eq:centralQ}: each $Q_{i,-a_i}$ passes only other indices and
frozen monomials commute up to powers of $v$. Hence each summand lies in $\mathcal L$.

Otherwise choose a source $i$ with an arrow $i\to j$. For $l=i,j$,
freezing $X_l$ deletes column $l$, preserving compatibility, acyclicity
and all tori defining the smaller finite upper bound. Thus induction
puts $f$ in the algebra generated by $\mathcal K$, $X_l^{\pm1}$ and
$X_h,X'_h$ for mutable $h\ne l$. Each generator shares a seed with $X_l$
(using frozen monomials for $\mathcal K$), so moving inverse powers left
gives $X_i^{N_i}f,X_j^{N_j}f\in\mathcal L$ for some $N_i,N_j>0$.

Since $i$ is a source, $u_{i,N_i}$ is a frozen unit and $T_i$ has
nonnegative mutable exponents with positive $j$th exponent $b_{ji}$. Thus
$W=Q_{i,N_i}\in\mathcal L$ has constant term one in $T_i$, so
$(1-W)^{N_j}=V X_j^{N_j}$ with $V\in\mathcal L$ since right extraction leaves all mutable exponents nonnegative. The identity
\[
1=\sum_{r=0}^{N_j-1}(1-W)^rW+(1-W)^{N_j}
\]
and \eqref{eq:centralQ} give
\[
 f=\sum_{r=0}^{N_j-1}(1-W)^r u_{i,N_i}^{-1}(X'_i)^{N_i}(X_i^{N_i}f)
   +V(X_j^{N_j}f)\in\mathcal L.\qedhere
\]
\end{proof}

\end{document}